\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.12in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[colorlinks=true,allcolors=black,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={Exponential Parallel Repetition for Multiplayer Commuting-Operator Games with Locally Identifiable Components},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Parallel repetition, modular recovery and the geometry of question support}
}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Id}{\mathbf{1}}
\newcommand{\wb}{\omega_{\mathrm{b}}}
\newcommand{\M}{\mathcal{M}}
\newcommand{\N}{\mathcal{N}}
\newcommand{\T}{\mathcal{T}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\KK}{\mathcal{K}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\cl}[1]{\overline{#1}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\diag}{diag}

\title{Exponential Parallel Repetition for\\
Multiplayer Commuting-Operator Games\\
with Locally Identifiable Components}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\maketitle
\begin{abstract}
We prove exponential parallel repetition at the commuting-operator value
for games with \(k\ge 3\) players whenever each player can identify the
connected component of the question tuple from their own letter. Two
supported tuples are adjacent if they differ in just one letter. The
result covers arbitrary positive weights on connected supports. For
one-copy gap \(\varepsilon>0\), the probability of winning all \(n\)
coordinates is at most \(\exp(-n\gamma\varepsilon^2/(128B))\), where
\(\gamma\) is a conditional variance constant, \(d\) is the product of the
answer alphabet sizes, and \(B=k(\ln d+k)\). The probability that the
fraction of wins exceeds the value by at least \(\delta\) is at most
\(\exp(-n\gamma\delta^3/(2048\varepsilon B))\) for
\(0<\delta\le\varepsilon\). Random cuts in \(k\) ordered lists let all
players correct the same family of conditional vectors. We prove the
modular recovery estimate used for these corrections directly for von
Neumann algebras, including type~III. For general question laws we use
the probability-weighted average \(\wb\) of the component values and
the gap \(e=1-\wb\). For the uniform law on \(x+y+z=0\pmod 3\), the
three questions are pairwise independent. We construct local filters
for which all six modular drops vanish while the minimum mean squared
distance of the normalized vectors to a common line after local
unitary corrections is \((3-\sqrt{7})/6\). Exponential repetition at
the original value for unrestricted question laws remains open.
\end{abstract}

\section{Repetition at the one-copy value}\label{sec:statement}

A referee draws a tuple of questions and sends one letter to each
player. In a parallel repetition each player sees a whole word before
answering. Even when the questions at different coordinates are
independent, conditioning on a few wins can change the distribution of
every remaining question and the state on which it is answered. We will
control both changes using the graph obtained by varying one player's
letter at a time.

\subsection{Games and question laws}

Fix \(k\ge 3\) and write \([k]=\{1,\ldots,k\}\). A game \(G\) has finite,
nonempty question and answer sets \(X_j,A_j\), a law \(\mu\) on
\(\prod_j X_j\) with support \(S\), and acceptance probabilities
\(V(x,a)\in[0,1]\). A commuting strategy consists of a unit vector
\(\psi\) in a complex Hilbert space and, for each question \(b\) of
player \(j\), a positive operator-valued measure (POVM)
\((E^j_{a_j\mid b})_{a_j\in A_j}\). Its effects are positive and sum
to the identity \(\Id\). Effects belonging to distinct players commute.
There is no dimension bound or commutation condition within one player.
The conditional probabilities and the game value are
\[
 p(a\mid x)=\Big\langle\psi,\prod_{j=1}^k E^j_{a_j\mid x_j}\psi\Big\rangle,
 \qquad
 \omega^{\mathrm{co}}(G)=\sup_{\psi,E}\sum_{x,a}\mu(x)V(x,a)p(a\mid x).
\]
The products are positive and sum to \(\Id\) over \(a\). Put
\[
 \varepsilon=1-\omega^{\mathrm{co}}(G),\qquad
 d=\prod_{j=1}^k |A_j|,\qquad B=k(\ln d+k).
\]
All logarithms are natural. In \(G^{\otimes n}\) the referee draws
\(n\) tuples independently from \(\mu\) and uses independent coins to
decide acceptance at each coordinate. Each player has an arbitrary
POVM for each local question word, with outcomes in \(A_j^n\). The
supremum of the probability of winning every coordinate is
\(\omega^{\mathrm{co}}(G^{\otimes n})\). Let \(W_n\) denote the fraction of wins.

When a construction specifies measurements only on the marginal
support, we complete each unused letter with the identity correction
and a deterministic POVM, giving one fixed answer the effect \(\Id\)
and all others zero. This convention also applies to letters that
disappear on restriction to \(G_D\) below. These scalar effects
commute with every other player's operators and leave every supported
score unchanged.

Join distinct \(x,x'\in S\) when they differ in one letter and denote
the component of \(x\) by \(D(x)\). We call the components
\emph{locally identifiable} if for each \(j\) there is a function
\(D_j\) with \(D_j(x_j)=D(x)\) on \(S\). For \(x_{-j}\) the tuple with
letter \(j\) deleted, set
\[
 \mathcal E_j(v)=\E_\mu\norm{v(x)-\E_\mu[v\mid x_{-j}]}^2,\qquad
 \Var_D(v)=\E_\mu\norm{v(x)-\E_\mu[v\mid D(x)]}^2 .
\]
Use the largest \(\gamma\in(0,1]\) for which
\begin{equation}\label{eq:poincare}
 \gamma\Var_D(v)\ \le\ \sum_{j=1}^k\mathcal E_j(v)
\end{equation}
for every scalar function \(v\) on \(S\). Expansion in an orthonormal
basis of the finite span of the values proves the same inequality for
Hilbert space valued functions. We give an explicit positive lower
bound below.

\begin{theorem}[Locally identifiable components]\label{thm:main}
Suppose the components are locally identifiable. For every \(n\ge 1\)
and every commuting word strategy,
\begin{align}
 \Pr[\text{all }n\text{ coordinates win}]
 &\le \exp\!\left(-\frac{n\gamma\varepsilon^2}{128 B}\right),
       \label{eq:all}\\
 \Pr[W_n\ge\omega^{\mathrm{co}}(G)+\delta]
 &\le \exp\!\left(-\frac{n\gamma\delta^3}{2048\varepsilon B}\right)
       \quad(0<\delta\le\varepsilon).\label{eq:threshold}
\end{align}
In particular \eqref{eq:all} holds for the supremum
\(\omega^{\mathrm{co}}(G^{\otimes n})\).
\end{theorem}

The hypothesis includes every support connected by single-letter changes,
with arbitrary positive weights. For example, the three-bit law on
\(\{000,100,010,001\}\) is covered for every choice of such weights.
Free games, in which the players' questions are independent, have
\(\gamma=1\). A disconnected example arises when the
referee first draws a common label, appends it to each player's question,
and uses a connected support conditional on that label.

For an arbitrary law, let \(G_D\) be the game with the same predicate
and law \(\mu(\,\cdot\mid D)\). Define
\[
 \omega_D=\omega^{\mathrm{co}}(G_D),\qquad
 \wb=\sum_D\mu(D)\omega_D,\qquad e=1-\wb .
\]
Conditioning here defines the benchmark. The repetition always uses
the original product law \(\mu^{\otimes n}\).

\begin{theorem}[Component benchmark]\label{thm:general}
For every question law and every integer \(n\ge 1\),
\begin{align}
 \omega^{\mathrm{co}}(G^{\otimes n})
 &\le \exp\!\left(-\frac{n\gamma e^2}{128 B}\right),\label{eq:ball}\\
 \Pr[W_n\ge\wb+\delta]
 &\le \exp\!\left(-\frac{n\gamma\delta^3}{2048 e B}\right)
           \quad(0<\delta\le e).\label{eq:bthreshold}
\end{align}
The probability bound holds for every commuting word strategy. When
\(e=0\), the first bound is \(1\). Thresholds above \(1\) give the
empty event.
\end{theorem}

\begin{proposition}\label{prop:visible}
For a fixed question law, \(\omega^{\mathrm{co}}(G)\le\wb\). Equality holds for
every choice of answer sets and predicate if and only if the components
are locally identifiable.
\end{proposition}
\begin{proof}
Restrict any strategy to each component to obtain the upper bound.
If all players can identify the component, take a tensor product of
near-optimal commuting strategies, one for each of the finitely many
components. Each player measures the factor indexed by the component
read from their letter. Measurements on distinct factors commute, as do
different players' measurements within a factor. Taking the supremum
gives equality.

Conversely, suppose two components share a letter of player \(j\).
Ask this player alone to name the component. The component benchmark
is \(1\). Summing the other POVMs shows that the player's answer law
depends only on \(x_j\), so the optimal score equals
\[
 \sum_{b\in X_j}\max_D \Pr_\mu[x_j=b,\ D(x)=D]<1 .
\]
Choosing a maximizing component at each letter attains this score.
\end{proof}

Thus Theorem~\ref{thm:general} implies Theorem~\ref{thm:main} and gives
the same conclusion for any particular game with \(\wb=\omega^{\mathrm{co}}(G)\).
The proposition characterizes equality of benchmarks. It leaves open
exponential repetition at the true value for unrestricted laws.

There is an operational way to read \(\wb\). Append \(D(x)\) to
each player's letter. On each component the extra label is constant,
so Proposition~\ref{prop:visible} gives the new game value \(\wb\).
Fixing \(x_{-j}\) already fixes \(D(x)\), since any two completions
are adjacent or identical. Thus the enlarged questions have exactly
the same deletion fibers, conditional weights and constant \(\gamma\).
An original word strategy may ignore the extra labels. The direction
of comparison matters when the labels convey new information.

\begin{lemma}\label{lem:gamma}
If \(|S|>1\), then \(\gamma\ge \min_{x\in S}\mu(x)/(|S|-1)\).
For singleton supports and product laws, \(\gamma=1\).
\end{lemma}
\begin{proof}
Set \(p_*=\min_S\mu\). Write \(E_D\) for the contribution from \(D\)
to the right side of \eqref{eq:poincare}, with the original weights
\(\mu(x)\). Join two vertices in \(D\) by a shortest path. Successive
steps change different letters, since otherwise one could shorten the
path. On a step changing \(j\), the conditional mean given \(x_{-j}\)
is the same at both endpoints. The squared increment is at most twice
the sum of the two squared deviations from this mean. The path uses
each pair (vertex, changed letter) at most once. Cauchy--Schwarz along
at most \(|S|-1\) steps gives
\[
 \norm{v(x)-v(x')}^2\le \frac{2(|S|-1)}{p_*}\,E_D .
\]
Take independent endpoints with law \(\mu(\,\cdot\mid D)\), divide by
two to obtain the conditional variance, and sum with weights \(\mu(D)\),
using \(\sum_D\mu(D)E_D\le\sum_D E_D\). For a singleton the variance
vanishes. For a product law expand in a product of orthonormal bases
whose first elements are the constants \(1\). Every nonconstant basis
term contributes its squared coefficient to the variance and to at
least one \(\mathcal E_j\).
\end{proof}

\subsection{Context and method}

The classical two-player repetition theorem of Raz~\cite{Raz} and
Holenstein's simplification~\cite{Holenstein} illustrate how a small
set of wins can be used to study a coordinate outside that set.
Rao~\cite{Rao} also treated concentration of the number of wins.
For classical multiplayer games, Dinur, Harsha, Venkat and
Yuen~\cite[Theorem~5 and the remark on pp.~37:6--7]{DHVY} prove
exponential repetition using the same \((k-1)\)-connection graph.
Their extension to disjoint components
requires each local question to occur in only one component. This is
precisely \(D_j(x_j)=D(x)\) on \(S\). To compare normalizations,
resample one uniformly chosen letter conditional on all the others.
The reversible chain has Dirichlet form \(k^{-1}\sum_j\mathcal E_j\),
whose kernel consists of the component constants. If their orthogonal
complement is nonzero and the uncapped gap there is \(\lambda\), then
\(\gamma=\min\{1,k\lambda\}\) in \eqref{eq:poincare}. For singleton
components throughout, \(\gamma=1\) by the cap.

For entangled strategies, Cleve, Slofstra, Unger and Upadhyay~\cite{CSUU}
proved perfect repetition for two-player XOR games. Chung, Wu and
Yuen~\cite[Theorem~1.1]{CWY} treat multiplayer free games with
independent questions. For anchored games see the STOC proceedings
paper of Bavarian, Vidick and Yuen~\cite[Theorem~5.1 and Section~5.3]{BVY},
including its multiplayer extension. Here we keep the given predicate,
allow arbitrary positive weights on connected supports and optimize
over separate commuting players. Combining players can change even
a free game. If player~1 must guess player~2's independent fair bit,
completeness of the other measurements bounds the score by \(1/2\).
A coalition containing both players scores \(1\).

\paragraph{Two-player comparisons.}
Song~\cite{Song} and Jain~\cite{Jain} give two-player entangled
repetition bounds with cubic dependence on the gap for all wins.
Jain charges a change in conditional relative entropy.
OpenAI~\cite[Lemmas~3.1 and 4.1]{OpenAI} uses resolvent purification
and mixed exposure for finite-dimensional entangled strategies.
For two commuting players, the value in the MIPRE
blueprint~\cite[Definitions~5.2--5.3 and Theorem~5.5]{MIPRE} uses
two POVM families \(E,F\). Sandhu~\cite[Section~6, (6.4)--(6.5)]{Sandhu}
distinguishes a general cubic all-win estimate from a quadratic one
for disjoint-block winning masks. Goel~\cite[Theorem~1.1, Lemmas~3.1
and 4.1 and Section~5]{Goel} combines commuting purification, mixed
exposure and component means to obtain a cubic threshold exponent
for a fixed question law. We give the arguments needed below
independently of these comparisons.

\paragraph{The simultaneous step.}
With two players, revealing one letter reveals the complement of the
other player. For \(k\ge3\) the singleton and complementary reveals
give \(2k\) distinct choices.

To see the difficulty, fix a coordinate \(i\) and a player \(j\).
Changing the information revealed at \(i\) from \(x_{-j}\) to \(x_j\)
gives a cost that controls a unitary depending only on \(x_j\).
The other letters at \(i\) must be retained coherently during this
comparison. Otherwise a separate correction for each tuple could
replace the single correction available to \(j\).
Section~\ref{sec:modular} proves the comparison, and
Section~\ref{sec:locality} locates all the unitaries in commuting
algebras.

All \(k\) comparisons must start with the same vectors.
Section~\ref{sec:budget} assigns positions to \(k\) random ordered
lists. When the cut for player \(j\) crosses \(i\), the priority of
\(i\) replaces that player's threshold. The other thresholds keep
their joint law. Thus the \emph{whole} pattern away from \(i\) has
the same distribution at every player's switch. This lets us multiply
the corrections on a single family before applying \eqref{eq:poincare}.
Section~\ref{sec:rates} derives the two exponents.
Section~\ref{sec:obstruction} shows why connectivity of the pairwise
projections alone does not justify this last alignment step.

\section{Modular recovery for a subalgebra}\label{sec:modular}

We give a self-contained proof of the operator data-processing estimate
in the form needed for the game. Its background is the modular theory
of Tomita and Takesaki~\cite{Takesaki}, Araki's relative modular
operator~\cite{Araki}, Kosaki's variational formula~\cite{Kosaki}
and Petz's work on sufficiency~\cite{Petz}. We derive the modular
identity, the comparison of relative powers and the passage to local
unitaries. The argument applies to type~III von Neumann algebras and
requires no trace. We use the spectral theorem, polar decomposition and
standard Hilbert space duality. Inner products are linear in the
second variable.

Faulkner, Hollands, Swingle and Wang~\cite{FHSW} relate relative
entropy loss to recovery fidelity for general von Neumann subalgebras.
Our application needs a specific choice of implementing vectors.
One unitary in the commutant must work for every neighbor of a fixed
row, and the target at a given neighbor must recur in every incident
row. The two algebras in \eqref{eq:rows} encode these requirements.

\subsection{The variational cost}

All operator algebras below are unital. Write \(\M'\) for the commutant
of \(\M\). Recall why a weakly closed self-adjoint algebra satisfies
\(\M=\M''\). The projection onto the closed orbit of a vector commutes
with the algebra. For the diagonal action on a finite tuple of vectors,
the commutant consists of matrices with entries in \(\M'\). The diagonal
action of any \(T\in\M''\) therefore commutes with the projection onto
the closed orbit of the tuple, so it carries the tuple into that orbit
closure. This is simultaneous strong approximation on finite sets.
The reverse inclusion in the bicommutant characterization follows from
weak closedness of commutants.

For positive functionals \(f\le g\) on \(\M\), put \(F=f(\Id)\),
\(G_0=g(\Id)\). Define for \(s>0\)
\begin{align}
 Q_s(\M;f,g)
 &=\inf_{Z\in\M}\left\{
 g\big((\Id-Z)^*(\Id-Z)\big)+s^{-1}f(ZZ^*)\right\},\label{eq:qs}\\
 h(\M;f,g)
 &=\int_0^\infty\left(Q_s(\M;f,g)-\frac{F}{1+s}\right)\,ds .
 \label{eq:h}
\end{align}
We suppress the functionals when they are understood, using their
restrictions on any subalgebra \(\N\subseteq\M\). The infimum of
continuous functions of \(s\) is upper semicontinuous, hence measurable.
We will use
\begin{equation}\label{eq:scalar}
 \frac{F}{1+s}\le Q_s(\M)\le\frac{FG_0}{sG_0+F},
 \qquad 0\le h(\M)\le F\ln(G_0/F),
 \qquad h(\N)\ge h(\M),
\end{equation}
with zero bounds when \(F=0\).

Indeed, replacing \(g\) by \(f\) can only decrease the objective.
Let \(t=s/(1+s)\) and \(Y=Z-t\Id\). Multiplying the modified
objective by \(t\) and subtracting \(t(1-t)F\) gives
\[
 t f(Y^*Y)+(1-t)f(YY^*)\ge 0 .
\]
If \(F=0\), positivity gives \(f=0\) and testing \(Z=\mathbf{1}\)
gives \(Q_s=h=0\). Otherwise \(G_0\ge F>0\).
Testing scalar \(Z=sG_0\Id/(sG_0+F)\) gives the upper bound. Integration
of \(F((s+F/G_0)^{-1}-(s+1)^{-1})\) gives the logarithm for \(F>0\).
The last inequality follows by limiting the set of tests in
\eqref{eq:qs}. Both \(Q_s\) and \(h\) are additive on finite direct sums
with the functionals split by block, and homogeneous under a common
nonnegative weight.

\subsection{One correction for a whole row}

Let \(\T\) be a von Neumann algebra on a separable Hilbert space
\(\KK\). Let \(\nu\) be a law on a finite set of pairs \((b,y)\)
and \(Y_b=\{y:\nu(b,y)>0\}\). Only letters of positive marginal mass
are used. In
\[
 \mathcal L=\bigoplus_b\big(\ell^2(Y_b)\otimes\KK\big)
\]
form columns \(u,w\) with entries
\(\sqrt{\nu(b,y)}\,u_{by}\) and \(\sqrt{\nu(b,y)}\,w_y\),
respectively. On \(\mathcal L\) take
\begin{equation}\label{eq:rows}
 \M=\bigoplus_b M_{Y_b}(\T),\qquad
 \N=\left\{\bigoplus_b\diag_{y\in Y_b}(Z_y):Z_y\in\T\right\}.
\end{equation}
Here \(M_{Y_b}(\T)\) consists of all matrices indexed by \(Y_b\) with
entries in \(\T\). A given \(Z_y\) in \(\N\) is reused in every incident
row. Write \(f,g\) for the vector functionals of \(u,w\) on \(\M\).

\begin{lemma}[Kosaki--Petz modular recovery]\label{lem:rows}
Suppose \(f\le g\) on \(\M\). For every \(\eta>0\) there are a private
Hilbert space \(\mathcal A\) with a fixed unit vector \(o\), unitaries
\(U_b\in(\T\otimes\Id_{\mathcal A})'\), and vectors
\(v_y\in\KK\otimes\mathcal A\) such that
\begin{equation}\label{eq:rowbound}
 \sum_{b,y}\nu(b,y)\norm{U_b(u_{by}\otimes o)-v_y}^2
 \ \le\ h(\N)-h(\M)+\eta .
\end{equation}
The same \(U_b\) works for every \(y\in Y_b\). The extension can be
separable. In finite dimension one may take \(\eta=0\) and
\(\dim\mathcal A\le 4(1+|Y|\dim\KK)\), where \(Y=\bigcup_bY_b\).
\end{lemma}

We use two arrays of vectors with the same index convention.
In each, \(M_2(\M)\) acts on rows by left multiplication and
\(\xi_{ij}\) denotes \(\xi\) in row \(i\), column \(j\), with zeros
elsewhere. Commutation with the scalar matrix units forces a common
action on the columns in both rows, with entries in \(\M'\) by
commutation with the diagonal action of \(\M\). The first array
introduces an arbitrary Fourier frequency to recover a pointwise
modular identity. The second uses that identity to represent \(f\)
by relative powers. We compare the powers in a common Hilbert space
and then extract the row unitaries.

\subsection{Modular conjugation on a cyclic space}\label{sec:tomita}

Let \(\Omega\) be cyclic and separating for a von Neumann algebra
\(\M\) on \(\HH\). Thus \(\M\Omega\) is dense and \(a\Omega=0\)
implies \(a=0\) for \(a\in\M\). The projection onto
\(\cl{\M'\Omega}\) is in \(\M\) and fixes \(\Omega\), so it is
\(\Id\). Also \(\Omega\) separates \(\M'\) by cyclicity for \(\M\).
The densely defined antilinear map
\[
 \mathsf{S}_0 a\Omega=a^*\Omega,\qquad a\in\M ,
\]
has adjoint extending \(b'\Omega\mapsto (b')^*\Omega\) for
\(b'\in\M'\), by commutation. It is closable. In this subsection
write \(\mathsf{S}\) for its closure and \(\mathsf{S}=J\Delta^{1/2}\) for the polar
decomposition.

We check the adjoint domain explicitly. If \(\zeta\in\operatorname{Dom}\mathsf{S}^*\),
define \(T_0 a\Omega=a\zeta\). The antilinear adjoint relation applied
to \(b^*a\Omega\) gives
\[
 \ip{a\zeta}{b\Omega}=\ip{a\Omega}{b \mathsf{S}^*\zeta}\qquad(a,b\in\M).
\]
Thus \(T_0\) is closable, and its closure \(T\) satisfies
\(T^*\Omega=\mathsf{S}^*\zeta\). For every unitary \(U\in\M\), the graph of
\(T\) is invariant under both \(U\oplus U\) and \(U^*\oplus U^*\).
Polar decomposition and spectral calculus give
\(T_m=T\Id_{[0,m]}(|T|)\in\M'\). Commuting with unitaries suffices,
since a self-adjoint contraction \(A\) is the real part of the unitary
\(A+i(\Id-A^2)^{1/2}\). Now \(T_m\Omega\to\zeta\) and
\(T_m^*\Omega=\Id_{[0,m]}(|T|)T^*\Omega\to \mathsf{S}^*\zeta\).
This proves that \(\mathsf{S}^*\) is the closure of the corresponding map
for \(\M'\).

The graph of \(\mathsf{S}\) is invariant under interchange of its coordinates,
hence \(\mathsf{S}^{-1}=\mathsf{S}\). In particular \(\mathsf{S}\) is injective with dense range.
Uniqueness of polar decomposition gives an antiunitary \(J\) with
\(J^2=\Id\) and \(J\Delta J=\Delta^{-1}\). Both \(\mathsf{S}\) and \(\mathsf{S}^*\)
fix \(\Omega\), so \(\Delta\Omega=\Omega\) and \(J\Omega=\Omega\).

\begin{lemma}\label{lem:boundary}
For every \(t\in\R\),
\begin{equation}\label{eq:boundary}
 \Delta^{it}J\M J\Delta^{-it}\ \subseteq\ \M' .
\end{equation}
\end{lemma}
\begin{proof}
First take \(x'=(x')^*\in\M'\). Minimize
\[
 \norm{x'\Omega-y\Omega}^2+\norm{y^*\Omega}^2
 \quad\text{over }y\in\M .
\]
Writing \(y=a+ib\) with \(a,b\) self-adjoint shows that deleting
\(ib\) removes \(2\norm{b\Omega}^2\), since \(x'\) commutes with
\(b\). For self-adjoint \(y\), completion of the square in the
commuting pair \(x',y\) allows us to clip \(y\) spectrally to
\([-\norm{x'}/2,\norm{x'}/2]\). The bounded ball is compact in
the weak operator topology, as one sees by taking a convergent subnet
of its matrix entries and using the common bound. Lower semicontinuity
of the norms gives a self-adjoint minimizer \(y\). Varying it in the
directions \(z,iz\) for \(z\in\M\) gives
\(\ip{\Omega}{x'z\Omega}=\ip{\Omega}{(zy+yz)\Omega}\).
Taking \(z=a^*b\) yields
\begin{equation}\label{eq:firstvar}
 \ip{a\Omega}{x'b\Omega}
 =\ip{a\Omega}{b y\Omega}+\ip{a y\Omega}{b\Omega}
 \qquad (a,b\in\M).
\end{equation}

Define \(R(u)a\Omega=a\exp(uy)\Omega\) for \(u\in\R\). By
\eqref{eq:firstvar} the derivative of \(\norm{R(u)a\Omega}^2\)
is \(\ip{R(u)a\Omega}{x'R(u)a\Omega}\). Integration in either
direction gives \(\norm{R(u)}\le\exp(|u|\norm{x'}/2)\).
Consequently these operators extend to a strongly continuous group.
The integrated differential identity extends to every vector by
density and the bound on compact \(u\)-intervals. On the core
\(\M\Omega\), \(\mathsf{S} R(u)=\exp(uy)\mathsf{S}\). By closedness the relation
holds on \(\operatorname{Dom}\mathsf{S}\), and
\[
 \Delta^{1/2}R(u)\xi=J\exp(uy)J\Delta^{1/2}\xi .
\]
For \(\xi\) supported on a compact spectral interval in \((0,\infty)\)
for \(\Delta\), move \(\Delta^{-1/2}\) to the first argument.
The derivative of \(\ip{\xi}{R(u)\xi}\) at zero is
\(\ip{\Delta^{-1/2}\xi}{J y J\Delta^{1/2}\xi}\).
The differentiable function \(\norm{R(u)\xi-\xi}^2\) has derivative
zero there. Thus \(\ip{\xi}{x'\xi}\) equals twice the real part of
this last inner product. Polarizing and conjugating by \(J\) gives
\begin{equation}\label{eq:multiplier}
 J x' J=\Delta^{1/2}y\Delta^{-1/2}+\Delta^{-1/2}y\Delta^{1/2}
\end{equation}
as compressed forms on every compact spectral interval in
\((0,\infty)\). This formulation does not require an unbounded
power of \(\Delta\) to be defined on \(y\xi\).

The two Fourier identities we need are
\begin{align}
 \int_{\R}\frac{e^{itu}}{2\cosh(\pi t)}\,dt
 &=\frac{1}{2\cosh(u/2)},\label{eq:fourier1}\\
 \int_{\R}e^{itu}\frac{\pi\,dt}{2\cosh^2(\pi t)}
 &=\frac{u}{2\sinh(u/2)} .\label{eq:fourier2}
\end{align}
The second expression is \(1\) at zero by continuity. To prove
these formulas, integrate around a rectangle with base \([-L,L]\)
and height \(i\), then let \(L\to\infty\). The vertical integrals
vanish by exponential decay. For \eqref{eq:fourier1} the base and
top give the factor \(1+e^{-u}\), and \(2\pi i\) times the residue
at \(i/2\) is \(e^{-u/2}\). For \eqref{eq:fourier2} the factor is
\(1-e^{-u}\), and expansion at the double pole gives
\(u e^{-u/2}\) for \(2\pi i\) times the residue.

At spectral values \(a,b>0\), the multiplier in
\eqref{eq:multiplier} is \(2\cosh((\ln a-\ln b)/2)\). Inverting
it by \eqref{eq:fourier1} gives the weak operator identity
\begin{equation}\label{eq:averaged}
 y=\int_{\R}\Delta^{it}Jx'J\Delta^{-it}\,
                       \frac{dt}{2\cosh(\pi t)} .
\end{equation}
For detail, on a compact spectral interval compress both sides of
\eqref{eq:multiplier} and replace \(\ln\Delta\) there by finite
spectral step functions converging in norm. For each step function
the integral map inverts the corresponding sum of two multiplications
block by block. The sums converge in norm, and the conjugations in
the integral converge in norm for each fixed \(t\). The integrable
kernel gives dominated convergence. The spectral projections increase
strongly to \(\Id\) as the intervals exhaust \((0,\infty)\), proving
\eqref{eq:averaged}. In particular the integral lies in \(\M\) for
every \(x'\in\M'\), by decomposing into self-adjoint parts.

To remove the average, use the first array with cyclic separating vector
\(\widetilde\Omega=\diag(\sqrt r\,\Omega,\Omega)\), \(r>0\).
Write \((r_1,r_2)=(r,1)\). On the defining core the Tomita map
takes \(\sqrt{r_j}\,a\Omega\) in position \(ij\) to
\(\sqrt{r_i}\,a^*\Omega\) in position \(ji\). Hence
\(\widetilde J\) interchanges the indices and applies \(J\), and
\(\widetilde\Delta\) on position \(ij\) equals
\((r_i/r_j)\Delta\). Take the commutant operator sending column
\(2\) to column \(1\) by \(x'\), zero elsewhere. Conjugation by
\(\widetilde J\) turns it into a row map from \(2\) to \(1\).
In column \(\ell\) the two powers contribute
\((r_1/r_\ell)^{it}(r_2/r_\ell)^{-it}=r^{it}\).
Thus the \(12\) row entry of the amplified integral in
\eqref{eq:averaged} gives
\[
 \int_{\R} e^{it\ln r}\Delta^{it}Jx'J\Delta^{-it}
                    \frac{dt}{2\cosh(\pi t)}\ \in\M
 \qquad(r>0).
\]
Take the commutator with any \(b'\in\M'\) and test between two
vectors. As \(\ln r\) ranges over \(\R\), the resulting continuous,
bounded, integrable scalar function of \(t\) has zero Fourier
transform. For uniqueness, convolve it with the centered Gaussian
densities of variance tending to zero. The Gaussian integral and
Fubini's theorem make each convolution zero, and boundedness and
continuity give pointwise convergence to the function. The Gaussian
transform itself follows by differentiation under the integral
and integration by parts.

The kernel is strictly positive, so the bicommutant identity gives
\(\Delta^{it}J\M'J\Delta^{-it}\subseteq\M\) for every \(t\).
Apply this conclusion to \(\M'\). Its closed Tomita operator is
\(\mathsf{S}^*\) with polar data \(J,\Delta^{-1}\), as proved above.
Changing the sign of \(t\) proves \eqref{eq:boundary}.
\end{proof}

\subsection{Relative powers as representing vectors}\label{sec:powers}

Assume for now that \(g\) is a faithful vector functional on \(\M\),
so \(g(Z^*Z)=0\) implies \(Z=0\), and that
\(\alpha g\le f\le g\) for some \(\alpha>0\). Write \(w\) for the
vector representing \(g\). Work on \(\HH_{\M}=\cl{\M w}\), identified
with the completion of \(\M\) for the inner product \(g(Z^*W)\).
The vector \(w\) is cyclic and separating there.

We justify that the restricted algebra is again a von Neumann algebra.
The restriction to this reducing subspace is faithful and isometric,
since every nonzero spectral projection of a positive operator remains
nonzero. Its unit ball is weak operator compact by restriction. To see
why this suffices, let \(A=A^*\) be in the bicommutant of the restricted
algebra. The finite-tuple argument above gives weak operator density,
and taking real parts gives weak density for self-adjoints. On each
finite tuple, the weak and norm closures of the convex set of images
under self-adjoints agree by separation. Thus self-adjoint elements
\(A_\lambda\) approximate \(A\) strongly. The resolvent identity and
the uniform bound \(1\) give strong convergence of the resolvents at
\(\pm i\). The same follows for continuous functions vanishing at
infinity by polynomial approximation in these two resolvents, which
together with constants separate points on the one-point
compactification. Choose such a function agreeing with the identity
on the spectrum of \(A\). Its values on \(A_\lambda\) are uniformly
bounded, so compactness puts \(A\) in the restricted algebra.
Taking real and imaginary parts finishes the assertion.

The form \(f(Z^*W)\) on \(\HH_{\M}\) is represented by a bounded
positive operator \(C_f\) with \(\alpha\Id\le C_f\le\Id\). Moving left
multiplication from one argument to the other shows that \(C_f\)
commutes with \(\M\). Hence \(v=C_f^{1/2}w\) represents \(f\).
Invertibility of \(C_f^{1/2}\) in the commutant makes \(v\) cyclic
and separating.

Let \(D_{\M}\) be the squared modulus of the closure of the
antilinear map
\[
 Zw\longmapsto Z^*v,\qquad Z\in\M.
\]
The subscript on \(D_{\M}\) indicates the algebra of the relative
operator. To see that the map is closable, use the second array,
with cyclic separating vector \(\diag(v,w)\).
Cyclicity and separation follow separately in each column. Taking
the adjoint of a matrix sends the \(12\)
core to the \(21\) core by the indicated rule. The four core entries
vary independently, so the map is closable and \(D_{\M}\) is the
\(12\) block of the modular operator for this array.

\begin{lemma}\label{lem:rep}
For every real \(t\), the vector
\[
 p_{\M}(t)=D_{\M}^{1/2+it}w
\]
represents \(f\) on \(\M\).
\end{lemma}
\begin{proof}
Use \(\Delta,J,\mathsf{S}\) for the second array's modular operators.
Since \(\mathsf{S} w_{12}=v_{21}\), we have
\[
 (p_{\M}(t))_{12}=\Delta^{it}Jv_{21}.
\]
Put \(A_t=\Delta^{it}J\). For any self-adjoint row observable \(X\),
antiunitarity and \(J\Delta J=\Delta^{-1}\) give
\(J\Delta^{it}J=\Delta^{it}\), so
\[
 A_t^{-1}XA_t=\Delta^{-it}JXJ\Delta^{it}\in M_2(\M)'
\]
by \eqref{eq:boundary} at time \(-t\). The commutant acts identically on
both rows, so the expectation of the conjugated observable on
\(v_{21}\) equals that on \(v_{11}\). The antiunitary \(A_t\)
fixes \(v_{11}\), since it fixes the diagonal vector and preserves
each diagonal block. Expectations of self-adjoint operators are real.
Applying this observation to the row observable with \(Z=Z^*\in\M\) in entry
\(11\) and zeros elsewhere gives
\(\ip{p_{\M}(t)}{Zp_{\M}(t)}=\ip{v}{Zv}=f(Z)\).
Linearity gives the assertion.
\end{proof}

\subsection{From resolvents to a squared distance}\label{sec:resolvent}

Make the same construction on \(\HH_{\N}=\cl{\N w}\subseteq\HH_{\M}\)
for the restrictions to a von Neumann subalgebra \(\N\). The
construction uses the same \(w\) and may give a different representing
vector for \(f|_{\N}\).

\begin{proposition}[Comparison of relative powers]\label{prop:comparison}
Under the faithfulness and comparability assumptions above,
\begin{equation}\label{eq:integrated}
 \int_{\R}\norm{p_{\M}(t)-p_{\N}(t)}^2
                \frac{\pi\,dt}{2\cosh^2(\pi t)}
 \ \le\ h(\N)-h(\M).
\end{equation}
\end{proposition}
\begin{proof}
On the core \(z=Zw\) the objective in \eqref{eq:qs} equals
\[
 \norm{w-z}^2+s^{-1}\norm{D_{\M}^{1/2}z}^2 .
\]
The core is dense in the form domain in the graph norm by definition
of the closed relative operator. Spectral calculus gives
\[
 z_{\M}(s)=s(s+D_{\M})^{-1}w,\qquad
 Q_s(\M)=\ip{w}{D_{\M}(s+D_{\M})^{-1}w}.
\]
Indeed the excess over this minimum at any \(z\) in the form domain is
\[
 \norm{z-z_{\M}(s)}^2+
 s^{-1}\norm{D_{\M}^{1/2}(z-z_{\M}(s))}^2 .
\]
The analogous minimizer \(z_{\N}(s)\) can be approximated in its
own form norm by elements of \(\N w\). For each such test the cost
is identical in the two problems. Discard the second square in the
excess and take the limit to get
\begin{equation}\label{eq:excess}
 \norm{z_{\M}(s)-z_{\N}(s)}^2\le Q_s(\N)-Q_s(\M).
\end{equation}
This uses no restriction relation between the two relative operators.

For \(a,b>0\), partial fractions and \eqref{eq:fourier2} give
\begin{equation}\label{eq:gram}
 \int_0^\infty \frac{a}{s+a}\frac{b}{s+b}\,ds
 =\frac{ab\ln(a/b)}{a-b}
 =\int_{\R}a^{1/2+it}b^{1/2-it}\frac{\pi\,dt}{2\cosh^2(\pi t)} .
\end{equation}
At \(a=b\) the value is \(a\). Thus the two families of scalar
functions of \(s\) and \(t\), respectively, have identical Gram
matrices. Expanding squared norms proves the same identity for
finite sums with arbitrary vector coefficients, including differences
of sums from two different spectral resolutions.

For spectral integrals, first cut the spectra to \([1/L,L]\).
On that interval \eqref{eq:gram} gives continuity in the respective
\(L^2\) norms as a function of \(a\), hence uniform approximation
by spectral step functions. Spectral orthogonality bounds the squared
error on the omitted part by the corresponding tail of the first
moment. For each operator this moment is finite, since
\(\norm{D_{\M}^{1/2}w}^2=F=\norm{D_{\N}^{1/2}w}^2\).
Approximate the two integrals separately and subtract in the ambient
space. The spectral projections of the two operators need not commute.
As \(w-z_{\M}(s)=D_{\M}(s+D_{\M})^{-1}w\), we obtain
\[
 \int_{\R}\norm{p_{\M}(t)-p_{\N}(t)}^2
             \frac{\pi\,dt}{2\cosh^2(\pi t)}
 =\int_0^\infty\norm{z_{\M}(s)-z_{\N}(s)}^2\,ds .
\]
Integrate \eqref{eq:excess} and cancel the identical subtraction
terms in \eqref{eq:h} to conclude.
\end{proof}

\paragraph{The faithful matrix case.}
The integrated estimate in this case also follows from the upper
boundary term of Yang~\cite[Theorem~II.1, (II.2)--(II.5)]{Yang}.
To identify the term, take the trace-preserving conditional expectation
\(E\) from a full matrix algebra onto a unital subalgebra. It is its
own Hilbert--Schmidt adjoint. For faithful density matrices
\(\rho,\sigma\), identify the smaller cyclic space by the isometry
\(Z E(\sigma)^{1/2}\mapsto Z\sigma^{1/2}\) for \(Z\) in the subalgebra.
Left and right multiplication give, in the normalized coordinates,
\begin{align*}
 p_{\M}(-t)&=\rho^{1/2-it}\sigma^{it},\\
 p_{\N}(-t)&=E(\rho)^{1/2-it}E(\sigma)^{-1/2+it}\sigma^{1/2}.
\end{align*}
With \(\Gamma\) as in Yang's (II.2), taking the adjoint gives
\[
 p_{\M}(-t)-p_{\N}(-t)
 =\rho^{-it}\big(\rho^{1/2}-\Gamma(1/2+it)\big)^*\sigma^{it}.
\]
The outer unitaries preserve the Hilbert--Schmidt norm. The weight
\(\pi/(\cosh(2\pi t)+1)=\pi/(2\cosh^2(\pi t))\) is even.
Keeping just this nonnegative term in (II.5) gives the squared
distance bound with coefficient one.

For masses \(F,G_0>0\), the matrix form of \eqref{eq:h} is
\(F\ln(G_0/F)-F\operatorname{Tr}\rho(\ln\rho-\ln\sigma)\),
as follows by integrating on the left and right spectral spaces.
The scalar term cancels on restriction, and both power vectors at
time \(t\) acquire the factor \(\sqrt F(F/G_0)^{it}\). Thus both
sides scale by \(F\). Domination concerns the original functionals,
with no order imposed on their normalized densities. The preceding
proof works directly with the two form cores, including when no
trace or conditional expectation is available.

\subsection{Local unitaries and removal of faithfulness}\label{sec:regularize}

\begin{proof}[Proof of Lemma~\ref{lem:rows}]
First assume \(g\) faithful and \(\alpha g\le f\le g\). By
\eqref{eq:fourier2} the measure in \eqref{eq:integrated} is a
probability measure. Choose \(t\) whose squared distance is at
most \(h(\N)-h(\M)\) plus an arbitrarily small tolerance.
By Lemma~\ref{lem:rep} the map
\[
 Zu\longmapsto Zp_{\M}(t),\qquad Z\in\M,
\]
is well-defined and isometric on its cyclic space. It intertwines
the actions of \(\M\), and the two closed cyclic spaces reduce
\(\M\). Extending by zero on the orthogonal complement gives a
partial isometry \(J_0\in\M'\) on the original space \(\mathcal L\)
with \(J_0u=p_{\M}(t)\). The matrix
\begin{equation}\label{eq:double}
 \begin{pmatrix}
 J_0 & \Id-J_0J_0^*\\
 \Id-J_0^*J_0 & -J_0^*
 \end{pmatrix}
\end{equation}
is unitary on a double copy by \(J_0J_0^*J_0=J_0\), and sends
\((u,0)\) to \((p_{\M}(t),0)\). The central row projections and
the matrix units in \eqref{eq:rows} force the commutant to act
separately in each row, identically on all its neighbors, by
operators in \(\T'\). Thus \eqref{eq:double} gives one unitary
per \(b\) on the privately doubled space. Every vector in
\(\cl{\N w}\) has entries \(\sqrt{\nu(b,y)}\,v_y\), since this
condition holds on the orbit and is closed. In particular it holds
for \(p_{\N}(t)\). The chosen squared distance is exactly the error
in \eqref{eq:rowbound}, with the unused second copy set to zero.

For general \(f\le g\), let \((e_m)_m\) be an orthonormal basis
of \(\KK\), and take \(c_m>0\) with \(\sum_m c_m^2=1\).
Use a private blank \(o\) and tags \(\ket{y,m}\) forming together
an orthonormal family. Put
\[
 h_y=\sum_m c_m e_m\otimes\ket{y,m}.
\]
The column with entries \(\sqrt{\nu(b,y)}\,h_y\) defines a faithful
functional \(g_0\) on \(\M\), which acts trivially on the tags.
Indeed, if a matrix annihilates the column, projection onto each
tag shows that every matrix entry annihilates every \(e_m\).
For \(0<\tau<1\), set
\[
 g_\tau=g+\tau g_0,\qquad f_\tau=(1-\tau)f+\tau g_\tau .
\]
Then \(g_\tau\) is faithful and \(\tau g_\tau\le f_\tau\le g_\tau\).
Omitting the outer weights \(\sqrt{\nu(b,y)}\), use reference entries
\(w_{\tau,y}=w_y\otimes o+\sqrt{\tau}\,h_y\) and, on a doubled tag
space, input entries
\[
 u_{\tau,by}=\sqrt{1-\tau}\,(u_{by}\otimes o)\ \oplus\
                         \sqrt{\tau}\,w_{\tau,y}.
\]
Place the reference in the first copy. Orthogonality of the tags
and copies gives the stated functionals. After removal of the weights
the reference still depends only on \(y\), and the input column
converges in norm to the original column with blank tags.

On both algebras the perturbed infimum \(Q_{s,\tau}\) is at least
\((1-\tau)Q_s\), by positivity. Testing any fixed \(Z\) and then
taking the infimum gives the reverse limit superior inequality.
With \(F_\tau=f_\tau(\Id)\), \(G_\tau=g_\tau(\Id)\),
\eqref{eq:scalar} gives
\[
 0\le Q_{s,\tau}-\frac{F_\tau}{1+s}
 \le
 \begin{cases}
 G_\tau,&0<s\le 1,\\
 F_\tau/(s(1+s)),&s\ge 1 .
 \end{cases}
\]
The masses are uniformly bounded. Dominated convergence gives
convergence of both \(h\) values. Use the faithful case on the
perturbed columns and apply the triangle inequality in the weighted
direct sum to replace \(u_\tau\) by \(u\). The resulting squared
error satisfies \eqref{eq:rowbound} for any prescribed \(\eta>0\).
No inverse of an effect is needed on its kernel.

For finite-dimensional \(\KK\) the first tag space has dimension
\(1+|Y|\dim\KK\). The fresh copy and \eqref{eq:double} each double
it. In this fixed space choose a convergent subsequence of the finitely
many unitary families as the tolerance tends to zero. The \(v_y\)
are bounded by \eqref{eq:rowbound} and positivity of each marginal
mass, so a further subsequence converges for all \(y\). This gives
the asserted zero tolerance.
\end{proof}

\section{Simultaneous locality}\label{sec:locality}

When applying Lemma~\ref{lem:rows} to player \(j\), we will take
\(\T\) to be the algebra generated by the other players. A correction
in its commutant must also commute with every other player's
correction. We ensure this before constructing any of the columns.

\begin{lemma}\label{lem:saturate}
A commuting word strategy can be represented, with the same
probabilities, on a separable Hilbert space with mutually commuting
player algebras \(\M_j\) containing the corresponding effects and
satisfying simultaneously
\begin{equation}\label{eq:locality}
 \T_j=\bigvee_{\ell\ne j}\M_\ell,\qquad \T_j'=\M_j
 \quad (j\in[k]).
\end{equation}
These identities persist when each player is given the full algebra
on a private separable register.
\end{lemma}
\begin{proof}
Restrict to the closed span of the words in all the effects applied
to \(\psi\), including the empty word. The finitely many effects are
self-adjoint, so this separable space reduces each of them. Begin with
the von Neumann algebras generated player by player. In order
\(j=1,\ldots,k\), replace the \(j\)-th algebra by the commutant of the
join of the others, where a join denotes the von Neumann algebra
generated by their union. Each step enlarges an algebra and preserves
commutation between players. Once equality holds at \(j\), subsequent
enlargements can only shrink the indicated commutant, which still
contains the \(j\)-th algebra. Thus all equalities hold at the end.

Tensor with the private registers and adjoin their full matrix
algebras to their respective owners. Commutation with every other
register's matrix units forces the identity on those registers.
Each matrix entry in the \(j\)-th register must now lie in the original
\(\T_j'=\M_j\). Conversely these entries commute with the other
players. Finite matrix compressions increasing strongly to the identity
give the same conclusion for separable registers.
\end{proof}

In particular we can apply Lemma~\ref{lem:rows} for each \(j\) on
the same initial space, with separate new registers. After extension
by identities, the \(j\)-th unitaries belong to the enlarged
\(\M_j\). The joins \(\T_j\) enter only as algebras of tests in
\eqref{eq:qs}. No player measures a joint system belonging to the
other players.

\section{Conditioning on wins by simultaneous random cuts}\label{sec:budget}

Fix a word strategy and a set \(C\subset[n]\) of \(m<n\) coordinates.
Let \(W\) be the event that all coordinates in \(C\) win. Write
\[
 p=\Pr(W)>0,\qquad h_0=\ln(1/p),\qquad I=[n]\setminus C,\qquad N_0=n-m .
\]
The mean conditional loss on the untested coordinates is
\(\ell=N_0^{-1}\sum_{i\in I}\Pr[i\text{ loses}\mid W]\).
The following estimate will drive both probability bounds.

\begin{lemma}[Conditional loss]\label{lem:loss}
For the component gap \(e=1-\wb\),
\begin{equation}\label{eq:loss}
 \sqrt e\ \le\ \sqrt\ell+
      2\sqrt{\frac{k(m\ln d+k h_0)}{N_0\gamma}} .
\end{equation}
\end{lemma}

The proof constructs a family indexed by an untested coordinate
and a fresh question tuple. Its squared lengths recover the posterior
question probabilities, its local measurements recover the conditional
loss, and its distances to functions of each complementary tuple have
a common bound. These are \eqref{eq:mass}--\eqref{eq:fitcost}.
The last estimate controls variation within a component. We also
need the first to control the cost of normalizing its mean.

\subsection{Revealed letters and coherent registers}\label{sec:patterns}

For each \(t\in I\) choose one of \(2k\) sets of players
\[
 L_j=\{j\},\qquad R_j=[k]\setminus\{j\}\qquad(j\in[k]).
\]
A full pattern \(\sigma\) specifies such a set at every \(t\). Write
\(X^t,A^t\) for question and answer tuples at coordinate \(t\).
A block \(\lambda\) fixes the questions \(c^t\) and answers \(a^t\)
on \(C\) and the revealed questions \(b^t\) indexed by \(\sigma(t)\)
on \(I\). Give it weight
\begin{equation}\label{eq:blockweight}
 q_\lambda=
 \Pr\big[X^t=c^t\ (t\in C),\
          X^t_{\sigma(t)}=b^t\ (t\in I)\big]
 \prod_{t\in C}V(c^t,a^t).
\end{equation}
Omit zero weights. The answer probabilities have yet to be included.

Condition the questions only on the specified question data. Let
\(\pi_\lambda(h)\) denote the resulting law of all hidden letters,
grouped as \(h=(h_1,\ldots,h_k)\) by player. With blank answer registers
prepare
\begin{equation}\label{eq:preparation}
 \xi_\lambda=\psi\otimes
   \left(\sum_h\sqrt{\pi_\lambda(h)}\,
       \ket{h_1}\otimes\cdots\otimes\ket{h_k}\right)
       \otimes\ket{\mathrm{blank}} .
\end{equation}
The middle vector factors over coordinates by independence. At a
single coordinate the hidden letters can be correlated. For instance,
under \(L_j\) all \(k-1\) other players share a coherent encoding of
their joint conditional law, each holding only their own letters.

For a local hidden word \(h_j\) let \(x_j^n(h_j)\) be the completed
question word in the block. Use \(E^j_{\mathbf a\mid\mathbf x}\)
for the given word POVM effects. Controlled by \(h_j\) and preserving
this label, player \(j\) applies the column
\begin{equation}\label{eq:columns}
 F_j(h_j)=
 \sum_{\mathbf a\in A_j^n:\ \mathbf a|_C=a_j^C}
   \big(E^j_{\mathbf a\mid x_j^n(h_j)}\big)^{1/2}
            \otimes\ket{\mathbf a}\langle\mathrm{blank}\rvert .
\end{equation}
Here \(a_j^C=(a_j^t)_{t\in C}\). The column vanishes off the blank
input. Its squared modulus on that input is bounded by the sum of
the full POVM, so the controlled operator \(F_j\) is a contraction.
The \(F_j\) and their adjoints commute across players. More generally,
one may use local instruments with these effects and orthogonal answer
labels, since only contraction, commutation and the squared norms
after readout enter the argument.

Within a block suppress \(\lambda\) and set
\[
 u=\Big(\prod_j F_j\Big)\xi,\qquad
 w_j=\Big(\prod_{\ell\ne j}F_\ell\Big)\xi .
\]
On \(\T_j\) including the other players' current registers, let
\(f,g_j\) be the vector functionals of \(u,w_j\). Then \(f\le g_j\),
since \(u=F_jw_j\) and \(F_j\) is a contraction in \(\T_j'\).
The block \emph{survives} if its realized branch mass
\(q_\lambda\norm{u}^2\) is positive. A positive formal weight
\(q_\lambda\) alone need not give a surviving block. With zero input
the functional \(f\) vanishes and \eqref{eq:scalar} gives zero cost.
Define one potential for each player by
\[
 H_j(\sigma)=\sum_\lambda q_\lambda\,h(\T_j;f,g_j).
\]
For every full pattern we have
\begin{equation}\label{eq:budget}
 \sum_\lambda q_\lambda\norm{u}^2=p,\qquad
 0\le H_j(\sigma)\le p\big(m\ln |A_j|+h_0\big)=:K_j .
\end{equation}
Indeed, hidden tuples and full answer words occupy orthogonal labels.
The squared norm at a given tuple and answer is the conditional
question weight times the expectation of the product of the commuting
effects. Summing with \eqref{eq:blockweight} proves the mass identity.
For the reference masses, bound the acceptance factors by \(1\).
Summing the other players' answers on \(C\) uses completeness, and
the omitted player has \(|A_j|^m\) choices of answers there. Thus
\(\sum_\lambda q_\lambda\norm{w_j}^2\le |A_j|^m\).
Use \eqref{eq:scalar} and concavity of \(\ln\) with weights
\(q_\lambda\norm{u}^2/p\), omitting zeros, to get the upper bound.

\subsection{Changing the information at one coordinate}\label{sec:missing}

Remove \(i\in I\) from the pattern and fix a background \(\rho\)
on \(I\setminus\{i\}\). Fix a block of these data with weight
\(q_\lambda\) as in \eqref{eq:blockweight}, leaving the whole tuple
at \(i\) unspecified. Use the shorter hidden registers, with the
coordinate \(i\) omitted, and for now insert a fixed tuple \(x\) into
the controls at \(i\). The input \(\xi\) is independent of \(x\).
On this common space define
\[
 u_x=\Big(\prod_{\ell=1}^k F_\ell(x_\ell)\Big)\xi,\qquad
 w_j(y)=\Big(\prod_{\ell\ne j}F_\ell(x_\ell)\Big)\xi,\qquad y=x_{-j}.
\]
With the tuple at \(i\) left out, the survival test uses the mass
\(q_\lambda\sum_{x\in S}\mu(x)\norm{u_x}^2\), averaging over that
tuple with its original law.
The notation \(F_\ell(x_\ell)\) retains all the other controls.

For each \(j\) use \eqref{eq:rows} with \(b=x_j\), \(y=x_{-j}\),
\(\nu(b,y)=\mu(x)\), \(\T=\T_j\) on the shorter space, and entries
\(u_x,w_j(y)\). Denote the resulting algebras by
\(\M_{j,\lambda}^{\,i},\N_{j,\lambda}^{\,i}\). On a row \(b\),
the common contraction \(F_j(b)\) commutes with every entry of the
matrix of tests, including off-diagonal entries. Applied diagonally
it takes the reference column to the input. This proves \(f\le g\)
on the full row algebra.

Let \(\rho[i\leftarrow L]\) denote insertion of reveal set \(L\)
at \(i\). We compute the two costs separately.
Revealing \(b\) leaves a coherent \(y\) register available to the
test algebra. Revealing \(y\) leaves \(b\) private to player \(j\),
so the test at \(y\) must be shared across rows.
\begin{align}
 \sum_\lambda q_\lambda\,h(\M_{j,\lambda}^{\,i})
   &= H_j(\rho[i\leftarrow L_j]),\label{eq:changeL}\\
 \sum_\lambda q_\lambda\,h(\N_{j,\lambda}^{\,i})
   &= H_j(\rho[i\leftarrow R_j]).\label{eq:changeR}
\end{align}
To prove \eqref{eq:changeL}, reveal \(b\) and retain \(y\) in the
other players' registers with amplitudes \(\sqrt{\Pr[y\mid b]}\).
Their join contains all matrices on the joint finite register, since
it contains the individual matrix units on each factor. The full
column for the row, weighted by \(\sqrt{\mu(b,y)}\), incorporates the
marginal mass of \(b\) by homogeneity. If only some labels occur,
compress to their span. For a projection \(P\) in the test algebra
supporting both columns \(u,w\), replacing \(Z\) by \(PZP\)
can only decrease \(\norm{(\Id-Z)w}\) and \(\norm{Z^*u}\).
Conversely any compressed test extends by zero. Hence unused labels
do not change the infimum or its integral.

For \eqref{eq:changeR}, reveal \(y\). The remaining letter \(b\)
is in player \(j\)'s private register, so distinct labels \(b\)
are orthogonal when testing on \(\T_j\). Indeed the restriction
of \(f\) to \(\N_{j,\lambda}^{\,i}\) is
\[
 (Z_y)_y\ \longmapsto\
  \sum_y\mu_{-j}(y)\sum_{b:\,(b,y)\in S}
        \Pr[b\mid y]\,\ip{u_{(b,y)}}{Z_y u_{(b,y)}} ,
\]
where \((b,y)\) inserts \(b\) in its original position and
\(\mu_{-j}\) is the marginal. For \(g\), replace \(u_{(b,y)}\)
by \(w_j(y)\). These are exactly the two functionals for the
\(R_j\) blocks, including the marginal weights. Taking the infima
separately in \(y\) proves the identity. The hidden registers at
the other coordinates remain coherent throughout.
Thus changing from \(R_j\) to \(L_j\) costs the right side of
\eqref{eq:changeR} minus that of \eqref{eq:changeL}. The mixture
over \(b\) occurs only in the former. Dephasing \(y\) in the latter
would lose the constraint of one unitary for the entire row.

Apply Lemma~\ref{lem:rows} to this same family \(u_x\) for all \(j\),
with disjoint private extensions initially blank. Suppress the blank
factors in the notation. By Lemma~\ref{lem:saturate}, the resulting
unitaries \(U_j(x_j)\) commute across players. With targets
\(v_j(x_{-j})\) from \eqref{eq:rowbound}, put
\begin{equation}\label{eq:fits}
 r_x=\Big(\prod_j U_j(x_j)\Big)u_x,\qquad
 s_j(x_{-j})=\Big(\prod_{\ell\ne j}U_\ell(x_\ell)\Big)v_j(x_{-j}) .
\end{equation}
The latter vector depends only on \(x_{-j}\) and fixed block data.
Unitarity gives
\(\norm{r_x-s_j(x_{-j})}=\norm{U_j(x_j)u_x-v_j(x_{-j})}\).

For player \(j\), let \(E^j_a\) read the answer at \(i\) from the
word register, assigning any unused labels to a fixed answer. Replace
it by \(U_j(x_j)E^j_a U_j(x_j)^*\). These are commuting measurements
across players. On \(r_x\) their joint probabilities, including the
total mass, equal the original register probabilities on \(u_x\).
Each measurement depends only on the player's letter and the fixed
block data.
At an unused letter we set \(U_j=\Id\) and use the deterministic
POVM specified in Section~\ref{sec:statement}.

\subsection{A common distribution of the other reveals}\label{sec:cuts}

For \(i\in I\) and a background \(\rho\), set
\[
 \Delta_j(i,\rho)=H_j(\rho[i\leftarrow R_j])-
                  H_j(\rho[i\leftarrow L_j])\ge 0 .
\]
The sign follows from \eqref{eq:changeL}, \eqref{eq:changeR} and
monotonicity in \eqref{eq:scalar}. We need one law of \(\rho\) that
bounds the sum of these costs for every \(j\).

In two-player mixed exposure as in \cite{OpenAI,Goel}, the two
choices for one player are the choices for the other in reverse.
Here each player has a separate pair. To see why matching individual
reveal probabilities would be insufficient, two positions with the
same owner both use its singleton reveal with probability
\(\int_0^1 t^2\,dt=1/3\) under a common uniform threshold. We must
preserve these correlations when changing the owner of the omitted
position.

Independently assign each position in \(I\) a uniform owner in
\([k]\) and a uniform priority in \([0,1]\). Sort each owner's list
by priority. Independently draw \(k\) uniform thresholds
\(\theta_1,\ldots,\theta_k\) in \([0,1]\). A position owned by
\(\ell\) uses \(L_\ell\) if its priority is below \(\theta_\ell\),
and \(R_\ell\) otherwise. Let \(\rho_i\) have the law of the
resulting pattern with \(i\) omitted.

\begin{lemma}[Random cuts]\label{lem:cuts}
For every \(j\) the same background laws satisfy
\begin{equation}\label{eq:telescoping}
 \sum_{i\in I}\E_{\rho_i}\Delta_j(i,\rho_i)\le kK_j .
\end{equation}
\end{lemma}
\begin{proof}
Generate the full lists and all thresholds except \(\theta_j\).
As \(\theta_j\) increases from \(0\) to \(1\), the \(j\)-owned
positions switch from \(R_j\) to \(L_j\) in order, with ties of
probability zero. Their drops telescope to the initial value of
\(H_j\) minus its final value, at most \(K_j\) by \eqref{eq:budget}.

Position \(i\) has owner \(j\) with probability \(1/k\). Conditional
on that event its priority is an independent uniform threshold for
the other \(j\)-owned positions at its switch. The thresholds of
the other owners are still independent and uniform. Thus the pattern
away from \(i\) at that instant has exactly the law of \(\rho_i\),
regardless of \(j\). The expected telescoping sum is the left side
of \eqref{eq:telescoping} divided by \(k\).
\end{proof}

The equality of background laws is what permits the joint choice
in \eqref{eq:fits}. Individual bounds averaged over different
backgrounds would not give one common family \(r_x\).

\subsection{Returning to the original question law}\label{sec:assembly}

Fix the target position \(i\). The background \(\rho\), the block
\(\lambda\) and all the correction and measurement tables are fixed
before a fresh \(x\sim\mu\) is drawn. In that summand player \(j\)
uses only \(x_j\) to select an entry. Take a direct sum over all
these finitely many \((\rho,\lambda)\), multiplying both vectors
in \eqref{eq:fits} in each summand by
\[
 \left(\frac{\Pr[\rho_i=\rho]q_\lambda}{p}\right)^{1/2}.
\]
These weights are independent of \(x\). Denote the assembled vectors
by \(r_{i,x}\) and \(s_{i,j}(x_{-j})\). Use the block diagonal
measurements, denoted \(M^j_{i,a_j\mid x_j}\), and define the positive
square root of the losing effect by
\[
 P_{i,x}=\left(\sum_a(1-V(x,a))\prod_j M^j_{i,a_j\mid x_j}\right)^{1/2}.
\]
The effects in the sum before weighting are positive and sum to
\(\Id\), so \(P_{i,x}\) is a contraction. In this subsection and the
next, \(\E\) averages a uniform \(i\in I\) and independently \(x\sim\mu\).

For every \(i\) and \(x\in S\), and for any prescribed \(\eta>0\)
in the last estimate, we have
\begin{align}
 \mu(x)\norm{r_{i,x}}^2
   &=\Pr[X^i=x\mid W],\label{eq:mass}\\
 \E\norm{r_{i,x}}^2&=1,\qquad
 \E\norm{P_{i,x}r_{i,x}}^2=\ell,\label{eq:readout}\\
 \E\sum_{j=1}^k\norm{r_{i,x}-s_{i,j}(x_{-j})}^2
 &\le a^2+\eta,\qquad
 a^2=\frac{k(m\ln d+k h_0)}{N_0}.\label{eq:fitcost}
\end{align}
For the first two lines, sum the word probabilities with the block
weights before normalizing any individual vector. At fixed \(x\)
the unscaled mass summed with \(q_\lambda\) is
\(\Pr[W\mid X^i=x]\). Inserting the losing effect also imposes a loss
at \(i\). The rotations preserve these two quantities. Dividing by
\(p\) and using Bayes' rule proves \eqref{eq:mass} and
\eqref{eq:readout}. For the last line, sum \eqref{eq:rowbound} using
\eqref{eq:changeL} and \eqref{eq:changeR}. By \eqref{eq:telescoping}
and \eqref{eq:budget} the contribution before tolerances is at most
\[
 \frac{1}{pN_0}\sum_{j,i}\E_{\rho_i}\Delta_j(i,\rho_i)
 \le \frac{k}{pN_0}\sum_j K_j
 =\frac{k(m\ln d+k h_0)}{N_0}.
\]
For fixed \(n\) only finitely many comparisons occur. Choose their
tolerances so the total weighted contribution is at most \(\eta\).

A separate estimate controls the lengths of the vectors,
\begin{equation}\label{eq:normbias}
 \E\big(\norm{r_{i,x}}-1\big)^2\le h_0/N_0 .
\end{equation}
Indeed, write \(\pi\) for the full question law given \(W\), with
marginals \(\pi_i\). Its density relative to \(\mu^{\otimes n}\)
is at most \(1/p\). Writing
\(D_{\mathrm{KL}}(\pi\Vert\nu)=\sum_{\pi>0}\pi\ln(\pi/\nu)\),
we have
\[
 h_0\ge D_{\mathrm{KL}}(\pi\Vert\mu^{\otimes n})
   =D_{\mathrm{KL}}\Big(\pi\,\Big\Vert\,\bigotimes_{i=1}^n\pi_i\Big)
       +\sum_{i=1}^n D_{\mathrm{KL}}(\pi_i\Vert\mu).
\]
The equality follows by expanding the logarithm, and every term is
nonnegative by \(-\ln t\ge 1-t\). Applying \(-2\ln t\ge 2(1-t)\)
to \(t=\sqrt{\mu(x)/\pi_i(x)}\) on the positive support gives
\[
 D_{\mathrm{KL}}(\pi_i\Vert\mu)\ge
  2-2\sum_x\sqrt{\pi_i(x)\mu(x)}
  =\sum_x\big(\sqrt{\pi_i(x)}-\sqrt{\mu(x)}\big)^2 .
\]
Retain only \(i\in I\) and use \eqref{eq:mass}.

\subsection{Alignment within each component}\label{sec:alignment}

\begin{proof}[Completion of the proof of Lemma~\ref{lem:loss}]
For fixed \(i\), put \(c_i(D)=\E_\mu[r_{i,x}\mid D(x)=D]\).
Conditional means minimize squared distance. In particular the
\(j\)-th energy of \(r_{i,x}\) is bounded by the corresponding fit
to \(s_{i,j}(x_{-j})\). Hence \eqref{eq:poincare} and
\eqref{eq:fitcost} give
\begin{equation}\label{eq:mean}
 \E\norm{r_{i,x}-c_i(D(x))}^2\le (a^2+\eta)/\gamma .
\end{equation}
When all fits are exact the rotated vectors agree along every
single-letter step. This forces a constant vector on each component.

Normalize \(c_i(D)\) to a unit vector \(z_i(D)\), choosing any unit
vector if the mean is zero. At fixed \(i,D\) abbreviate \(r=r_{i,x}\),
\(c=c_i(D)\), \(z=z_i(D)\) and put
\[
 b^2=\E[\norm{r}^2\mid i,D],\qquad s=\norm{c},\qquad v=b^2-s^2 .
\]
Since \(b\ge s\), we have \((b-s)^2\le v\). Orthogonality to the
mean gives
\[
 \E[\norm{r-z}^2\mid i,D]=v+(1-s)^2
       \le 3v+2(1-b)^2 .
\]
The reverse triangle inequality in \(L^2\) bounds \((1-b)^2\)
by \(\E[(1-\norm{r})^2\mid i,D]\). Combining \eqref{eq:mean} and
\eqref{eq:normbias}, we obtain
\begin{equation}\label{eq:normalize}
 \E\norm{r_{i,x}-z_i(D(x))}^2
 \le \frac{3(a^2+\eta)}{\gamma}+\frac{2h_0}{N_0}
 \le \frac{4(a^2+\eta)}{\gamma},
\end{equation}
where \(a^2\ge k^2 h_0/N_0\), \(k\ge3\) and \(\gamma\le1\).

This is where the component benchmark enters. For fixed \(i,D\)
the state \(z_i(D)\) is independent of the question inside \(D\).
Together with the block measurements, completed deterministically
on any letters absent in \(D\), it gives a commuting strategy for
\(G_D\). Its conditional loss is at least \(1-\omega_D\).
The states may vary with \(D\), which the original players may be
unable to identify. Averaging these lower bounds gives \(e\).
The triangle inequality in mean square now gives
\begin{align*}
 \sqrt e
 &\le \big(\E\norm{P_{i,x}z_i(D(x))}^2\big)^{1/2}\\
 &\le \big(\E\norm{P_{i,x}r_{i,x}}^2\big)^{1/2}
     +\big(\E\norm{r_{i,x}-z_i(D(x))}^2\big)^{1/2}\\
 &\le \sqrt\ell+2\sqrt{(a^2+\eta)/\gamma}.
\end{align*}
Let \(\eta\) tend to zero in this scalar inequality. No attainment
of the unitary infimum in infinite dimension is needed.
\end{proof}

\section{The repetition exponents}\label{sec:rates}

We prove Theorem~\ref{thm:general}. The case \(e=0\) is immediate,
so assume \(e>0\). For \(0\le z\le 1\) put
\[
 R(z)=\frac{\gamma z}{16B}.
\]
Since \(B\ge k^2\ge9\), \(R(z)\le1/144\). For \(x=R(e)\) or the
positive \(r\) below, \(1\le\lceil nx/2\rceil\le n\), and every
integer \(m<\lceil nx/2\rceil\) satisfies \(m<nx/2\).
If \(m,h_0\le nR(z)/2\), then \(N_0\ge n/2\) and
\[
 a^2=\frac{k(m\ln d+k h_0)}{N_0}\le B R(z)=\frac{\gamma z}{16}.
\]
Thus the additive term in \eqref{eq:loss} is at most \(\sqrt z/2\).

\subsection{Winning all coordinates}

Start with \(C=\varnothing\) and set \(t=\lceil nR(e)/2\rceil\).
Stop immediately if \(p=0\). For \(p>0\), stop if
\(h_0\ge n e R(e)/8\). At every step before
stopping with \(m<t\), we have \(m<nR(e)/2\) and
\(h_0<n e R(e)/8\le nR(e)/2\). Lemma~\ref{lem:loss} gives
\(\sqrt\ell\ge\sqrt e/2\). Add a coordinate whose conditional
loss is at least \(e/4\). This is a choice from the conditional
probabilities of the fixed strategy, made without observing any
realized transcript. After \(t\) additions without an earlier stop,
\[
 p\le(1-e/4)^t\le\exp(-n e R(e)/8)
    =\exp\!\left(-\frac{n\gamma e^2}{128 B}\right).
\]
The last bound also holds at either stopping condition. Winning
everything implies winning on \(C\). Taking the supremum proves
\eqref{eq:ball}.

\subsection{The upper tail of the win fraction}

Fix \(0<\delta\le e\). Independently forgive each loss with probability
\(1/2\) by tossing a fresh fair coin. We use this auxiliary record
only for the probability estimate. It has the same questions and
strategy, with predicate \((1+V)/2\). Every component gap is halved,
so the auxiliary benchmark gap is \(e/2\). Set
\[
 z=\frac{\delta^2}{8e},\qquad r=R(z),\qquad t=\lceil nr/2\rceil .
\]
For every fixed set \(C\) of size \(m<t\), the probability \(p\)
of auxiliary wins on \(C\) is at least \(2^{-m}\). Thus
\(h_0\le m\ln 2\) and \(m<nr/2\). The preceding estimate and
Lemma~\ref{lem:loss} lower bound the mean conditional auxiliary
loss on the remaining coordinates by
\[
 \left(\sqrt{e/2}-\frac{\sqrt z}{2}\right)^2
       \ge \frac e2-\frac{\delta}{4}.
\]
Here the difference before squaring is nonnegative since \(\delta\le e\).

Sample \(t\) positions uniformly without replacement, independently
of the record and the coins. Given any prefix of positions and their
auxiliary wins, the next position is uniform on the rest. Hence the
probability of \(t\) auxiliary wins is at most
\((1-e/2+\delta/4)^t\).

Now fix any original record with at most \((e-\delta)n\) losses.
After any \(m<t\) draws the remaining fraction of losses is at most
\[
 \frac{e-\delta}{1-m/n}\le e-\frac{3\delta}{4}.
\]
Indeed \(m/n<r/2=\gamma\delta^2/(256eB)\le\delta/2304\le\delta/4\),
using \(\delta\le e\). Thus
\((m/n)(e-3\delta/4)\le\delta/4\). On this record, at each draw
the next independent coin gives a conditional chance of an auxiliary
win of at least \(1-e/2+3\delta/8\). Comparing the resulting lower
bound for the probability of \(t\) auxiliary wins with the upper
bound gives
\begin{align*}
 \Pr[W_n\ge\wb+\delta]
 &\le \left(\frac{1-e/2+\delta/4}{1-e/2+3\delta/8}\right)^t
 \le (1-\delta/8)^t\\
 &\le\exp(-n\delta r/16)
   =\exp\!\left(-\frac{n\gamma\delta^3}{2048 e B}\right).
\end{align*}
The denominator \(1-e/2+3\delta/8\) lies in \([1/2,1]\).
Both ceiling choices lie between \(1\) and \(n\), including for
\(n=1\). This proves \eqref{eq:bthreshold} and completes the proof of
Theorem~\ref{thm:general}. Proposition~\ref{prop:visible} now gives
Theorem~\ref{thm:main} with \(e=\varepsilon\).

\section{A sharp ternary obstruction to simultaneous alignment}
\label{sec:obstruction}

We examine what would be needed to replace the component means in
\eqref{eq:mean} by a single vector on a disconnected support.
Even knowing the comparison costs for every proper split and all
the vector lengths does not suffice. In the example each component
is a single tuple. Its required answer parity can be fixed in advance,
so \(\omega_D=1\) for every \(D\) and \(\wb=1\). Theorem~\ref{thm:obstruction}
will give \(\omega^{\mathrm{co}}(G_f)=(3+\sqrt{7})/6\) for the failing
tables and quantify exactly the resulting obstruction for lines.

\subsection{The law, the filters and the alignment problem}

Take the uniform law on
\[
 S=\{(x,y,z)\in(\mathbb{Z}/3\mathbb{Z})^3:x+y+z=0\pmod 3\}.
\]
Every pair of letters occurs with probability \(1/9\) and determines
the third. Thus the law is pairwise independent, with complete pairwise
projections, and its single-letter graph has nine singleton components.
The three transversals are
\[
 \mathsf A=\{000,111,222\},\quad \mathsf B=\{012,120,201\},\quad
 \mathsf C=\{021,102,210\}.
\]
Each transversal uses every letter once at each site.
For a bit table \(f\colon S\to\{0,1\}\), let \(G_f\) require that the
sum modulo \(2\) of the three binary answers equal \(f(q)\). Write
\(a,b,c\) for the sums of \(f\) modulo \(2\) over
\(\mathsf A,\mathsf B,\mathsf C\), respectively.

In \(G_f\) the questions are ternary and the answers binary. In Wu and
Peng~\cite[Theorem~3 and Corollary~4]{WP}, the ternary Latin
condition concerns answer fibers. Their commuting bound under affine
inconsistency is for a consistency lift. Removing the extra devices
can increase the commuting value, so that bound does not give an
upper bound for the original game.

Give each player a three-dimensional flag and a qubit with full local
matrix algebras. Write \(\ket q\) for the three flags collectively.
On the qubits and on the full space respectively define
\[
 g(t)=\frac{\ket{000}+(-1)^t\ket{111}}{\sqrt{2}},\qquad
 \psi=\frac13\sum_{q\in S}\ket q\otimes g(f(q)).
\]
Let \(P_j(q_j)\) be the local projection onto flag \(q_j\). Put
\begin{equation}\label{eq:flags}
 u_q=\Big(\prod_j P_j(q_j)\Big)\psi
       =\tfrac13\ket q\otimes g(f(q)),\qquad v_q=3u_q .
\end{equation}
The success probability is exactly \(1/9\) at every tuple, so accepting
this branch leaves the question law unchanged. For any nonempty proper
\(J\subset[3]\), set \(K=[3]\setminus J\). In \eqref{eq:rows} use
\(q_J\) as the row index, \(q_K\) as the neighbor label and the full
algebra on the \(K\) systems as \(\T\). Take the input \(u_q\) and
reference \(w(q_K)=(\prod_{j\in K}P_j(q_j))\psi\), with the common
outer weights \(\sqrt{\mu(q)}\). Call \(h(\N)-h(\M)\) the drop for
the ordered split \(J\mid K\).

For local unitaries with arbitrary private extensions initially blank,
write \(r_q=\big(\prod_j U_j(q_j)\big)v_q\). Squared distance to the
line spanned by a unit vector \(\zeta\) is
\(1-|\ip{\zeta}{r_q}|^2\). Exact vector alignment means that a choice
of local unitaries makes all \(r_q\) identical, including their phases.

\begin{theorem}[Sharp obstruction]\label{thm:obstruction}
All six ordered splits have zero drop for every table \(f\).
Exact vector alignment holds precisely when \(a=b=c\), which occurs
for \(128\) of the \(512\) tables. These tables have value \(1\).
For each of the remaining \(384\) tables,
\begin{equation}\label{eq:obstruction}
 \omega^{\mathrm{co}}(G_f)=\frac{3+\sqrt{7}}{6},\qquad
 \min_{U,\ \norm{\zeta}=1}\E_q\big[1-|\ip{\zeta}{r_q}|^2\big]
       =\frac{3-\sqrt{7}}{6}.
\end{equation}
The latter constant also lower bounds the mean squared vector error
\(\E_q\norm{r_q-\zeta}^2\).
\end{theorem}

\subsection{Vanishing drops for every proper split}

Measuring the three qubits of \(v_q\) in the plus/minus basis yields
amplitude
\[
 \frac{1+(-1)^{f(q)+r_1+r_2+r_3}}{4}
\]
at output \(r\in\{0,1\}^3\), with the flag state unchanged. Thus the
answers are uniform on the four triples of the prescribed parity.
Every one- and two-answer marginal is uniform, independent even of
the entire question tuple. The conditional family therefore realizes
a nonsignaling parity distribution.

Write \(F,H\) for the input and reference functionals of the split.
If \(|J|=1\), the two flags in \(K\) already determine \(q\), so
\(w(q_K)=u_q\) at every supported entry. Then \(F=H\) even on
off-diagonal tests and both costs vanish.

If \(|J|=2\), every row has a single compatible \(K\) letter.
For a fixed flag at that remaining site, the reference is the sum
of three terms of \(\psi\). Their other flags are orthogonal, and
each \(g(t)\) has one-qubit density \(\Id/2\). At the remaining
site the input density is \(1/9\) times the fixed flag projection
tensored with \(\Id/2\), while the reference density is three times
as large. Thus \(F=H/3\) on \(\M\) and on \(\N\), with the same
outer weights. For proportional functionals \(F=\lambda H\),
\(0<\lambda\le1\), completion of the square makes
\(Z=s\Id/(s+\lambda)\) optimal in \eqref{eq:qs}, giving
\(h=F(\Id)\ln(1/\lambda)\) on either algebra. Here each cost is
\((\ln 3)/9\), so their difference vanishes.

For a pair \(J\) one can indeed choose a joint unitary of the pair
that resets its flags and corrects the sign without acting on the
third site. The pair knows the entire tuple. Factoring these unitaries
into functions of individual letters imposes further constraints.

\subsection{Cycle identities and the local bit sums}\label{sec:cycles}

Bene Watts, Harrow, Kanwar and Natarajan~\cite{BHKN} use refutation
words for XOR games. Bene Watts and Helton~\cite{BH} characterize
perfect play for 3XOR games. On our support the same three short
words test perfect play and give a quantitative bound. For a failing
table two of the words have negative sign. Their angular constraints
will determine the imperfect value and, via the winning projection,
the optimal conditional line error.

Consider the following words of supported questions, in the order
displayed.
\begin{center}
\begin{tabular}{@{}c*{6}{c}@{}}
\toprule
Transversals & \multicolumn{6}{c}{Questions in order}\\
\midrule
\(\mathsf A,\mathsf B\) & \(012\)&\(111\)&\(201\)&\(222\)&\(120\)&\(000\)\\
\(\mathsf A,\mathsf C\) & \(102\)&\(111\)&\(021\)&\(222\)&\(210\)&\(000\)\\
\(\mathsf B,\mathsf C\) & \(021\)&\(120\)&\(210\)&\(201\)&\(102\)&\(012\)\\
\bottomrule
\end{tabular}
\end{center}
In the first word the three players see \(012210\), \(110220\)
and \(211200\), respectively. Each string reduces to the empty
string by deleting adjacent equal pairs. The second word exchanges the
first two players. The third translates the first by \((0,1,-1)\)
modulo \(3\). In general translation by a supported triple permutes
the local letters and translates the transversal labels \(y-x\).
Thus, for any local reflections commuting across players, the product
of their three-site observables along any of the words is \(\Id\).
Commute different players' letters past each other and cancel adjacent
equal reflections at each site. The product of the prescribed signs
is negative exactly when the two transversal parities differ.

For sufficiency, consider the linear map over \(\mathbb{F}_2\)
\begin{equation}\label{eq:localbits}
 (\ell_1,\ell_2,\ell_3)\longmapsto
 \big((x,y,z)\longmapsto\ell_1(x)+\ell_2(y)+\ell_3(z)\big)
 \quad\text{on }S .
\end{equation}
In its kernel compare the equations at \((x,y,z)\) and
\((x+1,y-1,z)\). The first and second single-step differences agree
for every \(x,y\), so both are constant. Summing around a three-cycle
forces this constant to vanish in \(\mathbb{F}_2\). The third function
is then constant as well. The kernel consists of constant triples
with zero sum, of dimension \(2\). The rank is \(9-2=7\).
Every image table satisfies \(a=b=c\), since each transversal uses
each letter once at each site. These are two independent linear
conditions, so the image is precisely the \(2^7=128\) such tables.

For an image table, each player shifts the flag by minus the local
letter and applies the qubit sign \(\diag(1,-1)^{\ell_j(q_j)}\).
This takes every \(v_q\) to \(\ket{000}\otimes g(0)\) without any
residual phase. The local bits also win \(G_f\) perfectly.
If \(a,b,c\) are not all equal, exactly one is exceptional. Flip
the bit at any tuple \(q_0\) in that transversal. The new table is in the image of \eqref{eq:localbits}.
Thus every failing table is a local bit sum plus a single exception.
Local output flips and translation of \(q_0\) to \(000\) preserve the
value and reduce the calculation to \(f(q)=\Id_{\{000\}}(q)\).

\subsection{An upper bound for all commuting strategies}\label{sec:angle}

The difference of the two effects of a binary POVM is a self-adjoint
contraction \(T\). Add a private qubit in the first basis state and
replace \(T\) by the reflection
\[
 \begin{pmatrix}
 T&(\Id-T^2)^{1/2}\\
 (\Id-T^2)^{1/2}&-T
 \end{pmatrix}.
\]
Use the same private qubit for all letters at a site. Functional
calculus preserves cross-player commutation, and compression to the
initial qubits preserves each three-site expectation. Let \(R_q\)
be the product of the three reflections at \(q\) multiplied by
\((-1)^{f(q)}\), and let \(\xi\) be the extended state. The probability
of a win at \(q\) is
\[
 \tfrac12(1+\cos\theta_q),\qquad
 \theta_q=\arccos\operatorname{Re}\ip{\xi}{R_q\xi}\in[0,\pi].
\]
The angle is a metric on the unit sphere for the real inner product
\(\operatorname{Re}\ip{\cdot}{\cdot}\). Indeed, for two vectors making
angles \(\alpha,\beta\) with an intermediate vector, decomposing
along it and perpendicular to it bounds their inner product below by
\(\cos\alpha\cos\beta-\sin\alpha\sin\beta\). This proves the triangle
inequality for \(\alpha+\beta\le\pi\), and larger sums are automatic.

In a negative word \(q_1,\ldots,q_6\) the product of the \(R_q\)
is \(-\Id\) by Section~\ref{sec:cycles}. The vectors
\(\xi,R_{q_1}\xi,R_{q_1}R_{q_2}\xi,\ldots,-\xi\) form a path on
the sphere. The angle of each step is the corresponding \(\theta_q\)
by unitarity of the preceding prefix. Their sum is at least \(\pi\).

Take \(\mathsf A\) to have the exceptional parity. For each
transversal \(T'\in\{\mathsf A,\mathsf B,\mathsf C\}\) put
\[
 t_{T'}=\frac13\min\Big\{\pi,\sum_{q\in T'}\theta_q\Big\}.
\]
The two negative words imply \(t_{\mathsf A}+t_{\mathsf B}\ge\pi/3\)
and \(t_{\mathsf A}+t_{\mathsf C}\ge\pi/3\). Capping a total at
\(\pi\) preserves either constraint because the other total is
nonnegative. Moreover \(\sum_{q\in T'}\cos\theta_q\le3\cos t_{T'}\).
To prove this, decrease angles if necessary to reach total at most
\(\pi\), which only increases the cosines. At fixed total at most
\(\pi\), replacing any pair by their average weakly increases the
cosine sum, since
\[
 \cos u+\cos v=2\cos((u+v)/2)\cos((u-v)/2)
              \le 2\cos((u+v)/2).
\]
Among maximizers choose one of least sum of squared angles. Averaging
an unequal pair would contradict this choice, so the angles are equal.

The mean signed correlation is therefore bounded by
\begin{equation}\label{eq:anglebound}
 \frac{1}{9}\sum_{q\in S}\cos\theta_q
 \le \frac{\cos t_{\mathsf A}+2\cos(\pi/3-t_{\mathsf A})}{3}
 =\frac{2\cos t_{\mathsf A}+\sqrt{3}\sin t_{\mathsf A}}{3}\le\frac{\sqrt{7}}{3}.
\end{equation}
This gives \(\omega^{\mathrm{co}}(G_f)\le(3+\sqrt{7})/6\).

\subsection{Attainment and the sharp line error}\label{sec:sharp}

For the exception at \(000\), set
\[
 \alpha=\arctan(\sqrt{3}/2),\qquad \beta=\pi/3-\alpha,\qquad
 \phi(0)=(\pi-\alpha)/3,\quad \phi(1)=\phi(2)=-\alpha/3 .
\]
Share the Greenberger--Horne--Zeilinger (GHZ) state \(g(0)\).
At each site use the equatorial reflection
\(\ket{0}\mapsto e^{i\phi}\ket{1},\ \ket{1}\mapsto e^{-i\phi}\ket{0}\)
at the local angle. Its three-site correlation is
\(\cos(\sum_j\phi(q_j))\). The sum of angles is \(\pi-\alpha\) at
\(000\), \(-\alpha\) at \(111,222\), and \(\beta\) on the other
six tuples. Including the prescribed sign gives mean correlation
\((\cos\alpha+2\cos\beta)/3=\sqrt{7}/3\). This attains
\eqref{eq:anglebound} on three qubits. Translation and local output
flips handle every failing table.

For any permitted \(U_j(q_j)\), conjugate the local plus/minus
measurements by these unitaries. Their winning projection \(\Pi_q\)
satisfies \(\Pi_q r_q=r_q\), since the original measurements on
\(v_q\) return the prescribed parity with certainty. For every
common unit vector \(\zeta\),
\begin{equation}\label{eq:raybound}
 1-\ip{\zeta}{\Pi_q\zeta}
 \le 1-|\ip{\zeta}{r_q}|^2
 \le \norm{\zeta-r_q}^2 .
\end{equation}
The first inequality projects onto the line through \(r_q\) inside
the winning subspace. The second follows from
\(|1-\ip{\zeta}{r_q}|^2\ge0\). The measurements on the common
state \(\zeta\) give a legal commuting strategy. It follows that
the mean of the middle expression is at least
\((3-\sqrt{7})/6\), even with arbitrary private extensions and
independent rephasings of the \(r_q\).

For equality, reset the flags as before, use the diagonal qubit
unitaries \(\diag(1,e^{-i\phi(q_j)})\), and take
\(\zeta=\ket{000}\otimes g(0)\). For the single exception the squared
overlap at \(q\) is
\[
 |\ip{\zeta}{r_q}|^2
   =\frac14\left|1+(-1)^{f(q)}
            \exp\!\left(-i\sum_j\phi(q_j)\right)\right|^2 .
\]
This is precisely the win probability of the preceding GHZ strategy
at \(q\). Restoring the local signs and translated letters gives the
same optimum for all failing tables. This proves the sharp line
distance, rules out exact vector alignment when a cycle fails, and
completes the proof of Theorem~\ref{thm:obstruction}.

\subsection{An exact consistency criterion}\label{sec:consistency}

For this criterion let \(S\) again be any finite question support
on \(k\) sites. Fix commuting local unitary groups \(\mathcal G_j\),
including any chosen private extensions. Their abstract direct product
\(\mathcal G=\prod_j\mathcal G_j\) acts by multiplication because
different players commute, even if the action has a kernel. For unit
vectors \(v_q\) let \(v\) lie in the orbit of \(v_{q_0}\) for a fixed
reference tuple \(q_0\). Exact alignment requires every \(v_q\) to
lie in this orbit. Assuming this, choose \(R(q)\in\mathcal G\)
independently with \(R(q)v=v_q\), and put
\(H=\{h\in\mathcal G:hv=v\}\). For each player and each letter of
positive marginal mass fix an incident tuple \(s(j,x)\).
Here \(R_j(q)\) denotes the \(j\)-th group component of the chosen
lift \(R(q)\). The reveal sets of Section~\ref{sec:patterns} play
no role in this criterion.

\begin{proposition}\label{prop:consistency}
Under this orbit condition, exact simultaneous vector alignment is
equivalent to the existence of \(h(q)\in H\) satisfying
\begin{equation}\label{eq:consistency}
 h_j(q)=R_j(q)^{-1}R_j(s)h_j(s),\qquad s=s(j,q_j),
 \qquad j\in[k],\quad q\in S .
\end{equation}
For ray alignment the corresponding statement holds with the orbit
and stabilizer of a line.
\end{proposition}
\begin{proof}
The equations say that the \(j\)-th component of \(R(q)h(q)\)
is constant on each set of tuples sharing the \(j\)-th letter.
These components define functions \(\Lambda_j(q_j)\) whose product carries
\(v\) to \(v_q\). Their inverses align the vectors.
Conversely, if \(U(q)v_q=\zeta\) with \(U(q)\) given by local
functions, the tuple
\[
 U(q)^{-1}U(q_0)R(q_0)
\]
maps \(v\) to \(v_q\) and has components depending only on the
respective letters. It lies in \(R(q)H\). Factoring out \(R(q)\)
on the left gives \eqref{eq:consistency} in the stated order.
The same argument applies to lines.
\end{proof}

Each shared letter constrains just one component, but at each tuple
all the components must form one element of \(H\). In the flag example
one may first restrict to flag permutations and qubit sign flips.
At \(\ket{000}\otimes g(0)\) the stabilizer consists of permutations
fixing each zero flag and an even number of sign flips. The constraints
then reduce to the local bit problem \eqref{eq:localbits}.
Theorem~\ref{thm:obstruction} shows that enlarging to all local
unitaries preserves both parity constraints.

There is also a comparison using a reference from the family itself.
Let
\[
 \mathcal D=\inf_{U,\ \norm{\zeta}=1}\E_q\norm{U(q)v_q-\zeta}^2,\qquad
 \mathcal D_0=\inf_{s,L}\E_q\norm{v_q-L(q)v_s}^2 ,
\]
where \(U,L\) are products of local functions and \(s\) is a supported
tuple. Then
\begin{equation}\label{eq:reference}
 \mathcal D\le\mathcal D_0\le 2\mathcal D .
\end{equation}
For the first inequality use \(U=L^{-1}\) and \(\zeta=v_s\).
For the second let \(r_q=U(q)v_q\) and draw \(s\) independently
with the question law. Expanding the square gives
\[
 \E_{q,s}\norm{r_q-r_s}^2
 =2\E_q\norm{r_q-\E r_q}^2\le 2\E_q\norm{r_q-\zeta}^2 .
\]
Some \(s\) achieves this bound. Use \(L(q)=U(q)^{-1}U(s)\) and
take the infimum. Proposition~\ref{prop:consistency} concerns
actual solutions. In infinite dimension \eqref{eq:reference}
alone gives no attainment claim.

\subsection{Realization by conditioning a two-copy strategy}\label{sec:twocopy}

The zero drops occur in every surviving block of a conditioning step
on the original product law. Use \(f=\Id_{\{000\}}\) and augment each
answer set by a symbol \(\bot\) that always loses. Denote this game by
\(G^+\). Its value is still \((3+\sqrt{7})/6\). Every original strategy
is available, and replacing any \(\bot\) locally by \(0\) preserves
all earlier wins.

Now \(c\) denotes the first question tuple. Draw independent tuples
\(c,q\) for the two coordinates and
share the state \(\psi\) from \eqref{eq:flags}. Player \(j\) outputs
\(0\) at the first position if the local flag is \(q_j\), and \(\bot\)
otherwise. At the second position the player measures the qubit in
the plus/minus basis and outputs its bit. The two measurements act
on separate local registers and can be read together. A win at the
first position requires precisely a match of all flags with \(q\)
and \(c\ne000\). Therefore
\begin{equation}\label{eq:twocopy}
 \Pr[\text{first win}]=\frac19\frac89=\frac8{81},\qquad
 \Pr[\text{second win}\mid\text{first win}]=1 .
\end{equation}
Indeed \(q\) is still uniform given the first win, and the normalized
state before the qubit readout is \(v_q\). In the notation of
Section~\ref{sec:missing}, for each \(c\ne000\) the first answers
\(000\) have \(q_\lambda=1/9\) and \(\norm{u_q}^2=1/9\) for every
\(q\). Summing over \(q\) with its law gives branch mass \(1/81\).
These eight branches exhaust the first win. At \(c=000\), first
answers \(100\), for example, have positive formal weight but zero
realized mass, since the strategy never outputs \(1\) there. All
accepted transcripts at \(c=000\) have zero input. Their input
functional in \eqref{eq:qs} is zero and both costs vanish.

To check the coherent answer registers in \eqref{eq:columns}, let
\(Q_b\) be the plus/minus projections and use the fixed local isometry
\[
 \mathcal V\xi=\sum_{b=0}^1\ket b\otimes Q_b\xi .
\]
On a surviving block the local column is the matching flag projection
followed by \(\mathcal V\), with the first answer label fixed. The
joint effects are projections and so equal their positive square
roots. For a singleton \(J\) the reference already has the right
flag at the omitted site. Applying the same private isometry to
every entry of that row gives the input, so the two functionals
agree even on coherent off-diagonal tests. For a pair \(J\), both
densities on the remaining site are conjugated by the same isometry,
preserving their ratio \(1/3\). The private isometries on the omitted
sites disappear from the reduced input density. Thus all six drops
vanish on every surviving block.

In the direct sum of Section~\ref{sec:assembly} each surviving
summand has amplitude \(\sqrt{(1/9)/(8/81)}/3=1/\sqrt8\) on the
normalized image of \(v_q\). Thus the assembled vectors have norm
one, in agreement with \eqref{eq:mass}. The second
answer wins with certainty on the vector for its tuple. Local
conjugations preserve this property, so the winning projection
argument \eqref{eq:raybound} gives the same strictly positive lower
bound for alignment to a common line on the assembled space.
The two-copy strategy wins both coordinates with probability just
\(8/81\). This construction rules out an inference from the split
costs and norm bias alone. It gives no strategy producing such
conditional branches on a linear number of coordinates at
subexponential cost.

\section{Scope and finite checks}\label{sec:scope}

For every law with \(e>0\), Theorem~\ref{thm:general} gives
exponential all-win decay. When \(\wb>\omega^{\mathrm{co}}(G)\)
the threshold estimate gives no decay for thresholds between these
values, including \(\wb\). If \(\wb=1\), even the all-win bound
is trivial. The ternary example shows a limitation of alignment from
split costs and lengths. It gives no counterexample to repetition.
For unrestricted laws it remains open whether a gap below one in
the original commuting value always implies exponential all-win
decay, and whether every fixed threshold above that value has an
exponentially small upper tail.

The accompanying \texttt{verify.py} checks the active source and
evaluates finite examples. It finds deterministic optima for five
three-player games and for two copies of three of them. Equatorial
strategies and sampled fiber energies are illustrations. For the
cuts it compares signed coefficients in \eqref{eq:telescoping} with
exact priority counts through five positions for \(k=3\) and four
for \(k=4\). For three qubit filters it minimizes \eqref{eq:qs} on
the reference support, compares the resolvent and power integrals,
checks the individual costs and constructs a common unitary per row.
The spectral cutoffs and finite quadrature grids give numerical
comparisons with tolerances, without certified tail estimates.

A separate three-coordinate test uses \(\{000,100,010,001\}\).
Each player is asked for the sum of the question bits. The success
branch outputs zero at the first position and the measured qubit bit
at both others. A failure symbol \(2\) loses. Conditioning on the
first win, the program computes all \(36\) full patterns for each
player. For two choices of missing position, six backgrounds and three players
it compares the sum in \eqref{eq:changeL} with its full potential
in \(36\) cases and the sum in \eqref{eq:changeR} separately in
\(36\) cases. It also checks the \(36\) differences. A common offset
leaves the differences unchanged and fails both individual tests.
It compares reconstructed masses and loss with direct evaluation.

The program tests all six splits on all \(512\) ternary tables,
the restricted stabilizer equations, and all three one-entry
repairs for each of the \(384\) failing tables. It checks the
branch masses and coherent writes in \eqref{eq:twocopy}. Rational
examples test the rate constants, ceiling changes and sampling
without replacement, using nonnegative surrogates for \(\ln d\).
The results for arbitrary Hilbert spaces, all positive support
weights and every repetition length follow from the proofs above.

\section*{Formalization}
A companion Lean~4 library (Lean~4.35.0 and Mathlib, independently replayed by \texttt{leanchecker}, exported with \texttt{lean4export}, and checked by stock \texttt{nanoda\_bin} using only the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}) formalizes all thirteen numbered results of this paper---Theorems~\ref{thm:main}, \ref{thm:general}, and~\ref{thm:obstruction}; Propositions~\ref{prop:visible}, \ref{prop:comparison}, and~\ref{prop:consistency}; and Lemmas~\ref{lem:gamma}, \ref{lem:rows}--\ref{lem:rep}, \ref{lem:saturate}, \ref{lem:loss}, and~\ref{lem:cuts}---together with the two Section~6 statements~\eqref{eq:reference} and~\eqref{eq:twocopy}.

In the formalization, positive-support atoms of the question law are indexed by a finite type \(S\) equipped with an injection \(x\) into the product of finite question alphabets (every finite-support law admits this presentation via its positive support and inclusion), and commuting strategies range over arbitrary complex Hilbert spaces without dimension bounds. The accompanying script \texttt{verify.py} provides independent complementary numerical checks and is not a premise of any Lean theorem; full declaration mappings and reproduction commands appear in the release documentation.

\section*{Acknowledgments and disclosure}
Qian Peng and Peiwei Wu conceived the research program, shaped the theoretical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{document}